\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=25mm,right=25mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\ord}{ord}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pone}{\mathbb P^1}

\hypersetup{pdftitle={Weak foci of Lienard systems with a restoring force of fixed degree},pdfauthor={Giedrius Keraitis},pdfsubject={Version 1.1, 29 December 2026}}
\title{Weak foci of Li\'enard systems with a restoring force of fixed degree}
\author{Giedrius Keraitis\\\small Independent researcher}
\date{Version 1.1, 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $H^*_{n,m}$ be the largest finite order of a weak focus of a polynomial Li\'enard system $\dot x=y-F(x)$, $\dot y=-g(x)$ with $\deg F'\le n$ and $\deg g\le m$, and let $\widehat H_{n,m}$ be the largest number of small hyperbolic limit cycles bifurcating from such a focus. For $m\ge1$ and $n\ge\max(m-1,2)$ we prove
\[
n-\Big\lfloor\frac{n+1}{m+1}\Big\rfloor\ \le\ \widehat H_{n,m}\ \le\ H^*_{n,m}\ \le\ n-\Big\lfloor\frac{n+1}{m+1}\Big\rfloor+\frac{(m-1)(m-2)}2 .
\]
For fixed $m$ the two maxima therefore have the same leading term $mn/(m+1)$ with bounded error. The equivalence remains valid for $m=o(\sqrt n)$. The upper bound follows from the divisor of a power of a Wronskian on the Riemann sphere and allows coincident critical values. For every fixed real $g$ of degree $m$ with indecomposable primitive, varying the damping alone produces at least the stated number of hyperbolic cycles. The construction allows gaps between successive odd orders. For cubic restoring forces we recover the maxima of Christopher and Lynch for $4\le n\le22$ by exact determinant and root certificates.
\end{abstract}

\section{Introduction}

Consider the polynomial Li\'enard system
\begin{equation}\label{eq:lienard}
\dot x=y-F(x),\qquad \dot y=-g(x),\qquad F(0)=0,\quad g(0)=0<g'(0).
\end{equation}
When $f(0)=F'(0)=0$, the linearisation has eigenvalues $\pm i\sqrt{g'(0)}$ and the origin is a weak focus or a centre. If it is a weak focus of finite order $K$, at most $K$ small limit cycles bifurcate from it under perturbation. Let $H^*_{n,m}$ be the largest finite order with $\deg f\le n$, $\deg g\le m$. Christopher and Lynch \cite{cly} recall the bounds $\lfloor(n+m-1)/2\rfloor\le H^*_{n,m}\le\lfloor nm/2\rfloor$ and, from a parameter count, predict
\begin{equation}\label{eq:cl}
\mathcal C(n,m)=\Big\lfloor\frac{m(n+2)}{m+1}\Big\rfloor+m-3\qquad(n>m>1)
\end{equation}
for the complex problem. They also discuss the real problem, where degree three is exceptional. We compare their cubic results with our certificates in Section~\ref{sec:m3}. Han, Tian and Yu \cite[Corollary~1.6]{hty} gave the lower bound $\max\{\lfloor\frac{m-2}3\rfloor+\lfloor\frac{2n+1}3\rfloor,\lfloor\frac{n-2}3\rfloor+\lfloor\frac{2m+1}3\rfloor\}$ for the number of small cycles, which grows like $\frac23n$ for fixed $m$. Han and Romanovski \cite{hr} gave lower bounds for the number of all limit cycles of Li\'enard systems, a different quantity. Borodzik and \.{Z}o\l{}\k{a}dek \cite{bz} proved $H^*\le(nm+3n+3m+1)/4$ for curves with one branch at the origin. For fixed $m$ these bounds already grow linearly in $n$. We determine the leading coefficient by bounding the gap independently of $n$. Let $\widehat H_{n,m}$ be the largest number of small hyperbolic limit cycles that bifurcate from a weak focus of finite order under perturbations with $\deg f\le n$, $\deg g\le m$, allowing $f(0)$ to vary. A focus of order $K$ produces at most $K$ small cycles (Lemma~\ref{lem:upper-cycles} in Appendix~\ref{app:return}), so $\widehat H_{n,m}\le H^*_{n,m}$.

\begin{theorem}\label{thm:main}
For $m\ge1$ and $n\ge\max(m-1,2)$,
\[
n-\Big\lfloor\frac{n+1}{m+1}\Big\rfloor\ \le\ \widehat H_{n,m}\ \le\ H^*_{n,m}\ \le\ n-\Big\lfloor\frac{n+1}{m+1}\Big\rfloor+\frac{(m-1)(m-2)}2 .
\]
For every fixed real $g$ of degree $m$ with $g(0)=0<g^\prime(0)$ whose primitive $G(x)=\int_0^x g(t)\,dt$ is indecomposable over $\C$, the lower bound on the number of cycles can be realised by varying $f$ alone. The initial focus has order at least that bound. For a nonempty Zariski open set of normalised $g$ the largest finite focus order for that $g$ equals the lower bound.
\end{theorem}

For $m=1$ both maxima equal $\lfloor n/2\rfloor$, and for $m=2$ they equal $\lfloor(2n+1)/3\rfloor$. For $m\ge3$ the lower bound for $\widehat H_{n,m}$ grows like $\frac m{m+1}n$, faster than the bound of \cite{hty}. The gap between the bounds is $1+m(m-3)/2$, independent of $n$. The prediction \eqref{eq:cl} equals the lower bound plus $m-2$ for all $n>m\ge2$; for $m=3$ it equals the upper bound, and for $m\ge4$ it lies strictly between the bounds.

\paragraph{Growing degrees.}
For either maximum $X_{n,m}$, write $M=n-\lfloor(n+1)/(m+1)\rfloor$. Since $|M-mn/(m+1)|<1$, Theorem~\ref{thm:main} gives
\[
 \left|X_{n,m}-\frac{mn}{m+1}\right|\le 1+\frac{(m-1)(m-2)}2.
\]
Thus as $n\to\infty$ with $m=m(n)\ge1$ we have
\[
 X_{n,m}\sim\frac{mn}{m+1}\quad(m=o(\sqrt n)),\qquad
 n-X_{n,m}\sim\frac{n}{m+1}\quad(m=o(n^{1/3})).
\]
Indeed the respective relative errors are $O(m^2/n)$ and $O(m^3/n)$, with absolute constants.

The proof works with the pair $(P,\Phi)=(2G,F)$, $G'=g$. Section~\ref{sec:setting} recalls the order $R(P,\Phi)$ from \cite{omo}. Section~\ref{sec:upper} proves the upper bound in the more general form of Theorem~\ref{thm:upper}, and Section~\ref{sec:lower} proves the lower bound. Section~\ref{sec:m3} provides independent certificates for $H^*_{n,3}$ and $\widehat H_{n,3}$ for $4\le n\le22$, and Section~\ref{sec:open} lists what remains open.

\section{The order of a pair}\label{sec:setting}

Let $p,q\in\C[t]$ with $p=t^2+O(t^3)$. Put $w=t\sqrt{p(t)/t^2}$ near $t=0$ and let $T$ be the inverse series. Define $R(p,q)$ as the first odd exponent with nonzero coefficient in $q(T(w))$, or $\infty$ if there is none \cite{omo}. Let $\sigma(t)=T(-w(t))$, the germ of the involution with $p\circ\sigma=p$ and $\sigma(t)=-t+O(t^2)$. Since $q(\sigma(t))-q(t)=q(T(-w))-q(T(w))$ is minus twice the odd part of $q\circ T$ and $w=t+O(t^2)$, we have $R(p,q)=\ord_{t=0}(q\circ\sigma-q)$, so
\begin{equation}\label{eq:inf}
R(p,q)=\infty\iff q\circ\sigma=q .
\end{equation}

With $a=\sqrt{g'(0)}$, replacing $y$ by $y/a$ and time by $a$ times time replaces $(F,g)$ by $(F/a,g/a^2)$. This preserves degrees, indecomposability of the primitive, and the restriction to varying $F$ alone. Henceforth $g'(0)=1$. Now, put $P=2G=t^2+O(t^3)$ and $x=T(w)$. Since $P(T(w))=w^2$ gives $g(T(w))T'(w)=w$, multiplying time by $T'(w)>0$ brings \eqref{eq:lienard} to
\begin{equation}\label{eq:normal}
w'=y-F(T(w)),\qquad y'=-w .
\end{equation}
For $K\ge1$ the origin is a weak focus of order $K$ exactly when the first nonzero odd coefficient of $F(T(w))$ has degree $2K+1$, and a centre when all odd coefficients vanish \cite{cl,gt}; Lemma~\ref{lem:upper-cycles} below shows directly that the displacement map then has order $2K+1$. Hence
\begin{equation}\label{eq:dict}
R(P,F)=2K+1,\qquad \deg P=\deg g+1,\qquad \deg F=\deg f+1,
\end{equation}
as in \cite[Section~6]{omo}. The coefficient of $w$ in $F(T(w))$ is $F'(0)=f(0)$, so a weak focus has $f(0)=0$.

\section{The upper bound}\label{sec:upper}

\begin{theorem}\label{thm:upper}
Let $p,q\in\C[t]$, $p=t^2+O(t^3)$, $\deg p=d\ge2$, $\deg q\le L$, $L\ge\max(d-1,2)$. If $R=R(p,q)<\infty$ then
\[
R\le 2\sum_{k=1}^{d-1}\Big\lfloor\frac{L-k}{d}\Big\rfloor+(d-1)(d-2)+1=2L-2\Big\lfloor\frac Ld\Big\rfloor+(d-1)(d-4)+1 .
\]
\end{theorem}

The two expressions agree by Hermite's identity $\sum_{j=0}^{d-1}\lfloor(x+j)/d\rfloor=\lfloor x\rfloor$ with $x=L-d+1$, which gives
\begin{equation}\label{eq:closed}
\sum_{k=1}^{d-1}\Big\lfloor\frac{L-k}{d}\Big\rfloor=L-d+1-\Big\lfloor\frac Ld\Big\rfloor .
\end{equation}
The right-hand side of Theorem~\ref{thm:upper} does not decrease when $d$ increases by one: $\lfloor L/d\rfloor\ge\lfloor L/(d+1)\rfloor$, and $(d-1)(d-4)$ grows by $2d-4\ge0$.

\subsection{Continuations and their Wronskian}

Write $z$ for the value of $p$ and $x_\pm(z)=T(\pm\sqrt z)$. Then $\Delta(z)=q(x_+(z))-q(x_-(z))$ is twice the odd part of $q\circ T$ at $w=\sqrt z$, so
\begin{equation}\label{eq:delta}
\ord_{z=0}\Delta=\tfrac R2 .
\end{equation}
Let $\Sigma\subset\C$ be the set of critical values of $p$; it contains $0$. For $z_0\in\C$ let $e_1,\dots,e_k$ be the multiplicities of the distinct roots of $p(x)=z_0$ and $\mu(z_0)=d-k$. Then
\begin{equation}\label{eq:mu}
\sum_{z_0\in\Sigma}\mu(z_0)=\deg p'=d-1 .
\end{equation}

Fix $z_*\notin\Sigma$ near $0$ and label the roots of $p(x)=z_*$ as $x_1,\dots,x_d$ with $x_1=x_+(z_*)$, $x_2=x_-(z_*)$. Continuation along loops in $\C\setminus\Sigma$ permutes the roots through a finite group $G\le S_d$; let $N=|G|$. For $\alpha\in\C^d$ put $f_\alpha=\sum_i\alpha_iq(x_i)$. The map $\phi\colon\alpha\mapsto f_\alpha$ is equivariant. Let $V$ be the span of all continuations of $\Delta=f_{e_1-e_2}$ and $r=\dim V$. Then $1\le r\le d-1$, because $\Delta\not\equiv0$ and $V\subset\phi(\C^d_0)$, where $\C^d_0$ is the hyperplane $\sum_i\alpha_i=0$. Each loop acts on $V$ by a matrix $M_\gamma$ with $M_\gamma^N=I$.

Let $W$ be the Wronskian of a basis of $V$ with respect to $z$. It is not identically zero, and continuation multiplies it by $\det M_\gamma$, an $N$-th root of unity. So $W^N$ is single-valued on $\C\setminus\Sigma$. Near each point of $\Pone$ the roots, and hence $W$, have convergent Puiseux expansions with finitely many negative exponents. Thus $W^N$ is rational. With $\ord_{z_0}W=\frac1N\ord_{z_0}W^N$,
\begin{equation}\label{eq:sum}
\sum_{z_0\in\Pone}\ord_{z_0}W=0 .
\end{equation}

\begin{lemma}\label{lem:wr}
Let $g_1,\dots,g_r$ be convergent Puiseux series in $s$ as $s\to0$, or in $s^{-1}$ as $s\to\infty$, with $g_j=a_js^{\alpha_j}(1+o(1))$, $a_j\ne0$ and pairwise distinct real $\alpha_j$. In the same limit their Wronskian with respect to $s$ is
\[
\Big(\prod_ja_j\Big)\prod_{a<b}(\alpha_b-\alpha_a)\;s^{\sum_j\alpha_j-r(r-1)/2}\,(1+o(1)).
\]
\end{lemma}

\begin{proof}
Termwise differentiation gives $g_j^{(i-1)}=a_js^{\alpha_j-i+1}\big((\alpha_j)_{i-1}+o(1)\big)$, where $(\alpha)_k$ is the falling factorial; this holds also when $(\alpha_j)_{i-1}=0$. Take $a_js^{\alpha_j}$ out of column $j$ and $s^{-(i-1)}$ out of row $i$. The remaining determinant is $\det\big((\alpha_j)_{i-1}\big)+o(1)$, and $\det\big((\alpha_j)_{i-1}\big)$ is the Vandermonde determinant $\prod_{a<b}(\alpha_b-\alpha_a)\ne0$.
\end{proof}

\subsection{Finite points}

Let $z_0\in\C$ and let $\gamma_0$ be a small loop around it. The action of $\gamma_0$ on $V$ is diagonalisable; write $V=\bigoplus_\lambda V_\lambda$. For $\lambda=e^{2\pi i\theta}$, $\theta\in[0,1)$, and $0\ne f\in V_\lambda$, the function $(z-z_0)^{-\theta}f$ is single-valued near $z_0$ and $f$ is bounded, so the exponents of $f$ lie in $\theta+\Z_{\ge0}$. Choose in each $V_\lambda$ a basis with strictly increasing orders. Orders from different eigenspaces have different fractional parts, so the union is a basis of $V$ with pairwise distinct orders $\alpha_1,\dots,\alpha_r$, and Lemma~\ref{lem:wr} gives
\begin{equation}\label{eq:local}
\ord_{z_0}W=\sum_j\alpha_j-\frac{r(r-1)}2 .
\end{equation}

\begin{lemma}\label{lem:finite}
Let $t(z_0)=\sum_{\lambda\ne1}\dim V_\lambda$. Then $t(z_0)\le\mu(z_0)$. If $r=1$, then $\ord_{z_0}W\ge0$ for $z_0\ne0$ and $\ord_0W=R/2$. If $r\ge2$, then
\[
\ord_{z_0}W\ge-\mu(z_0)\Big(r-\frac32\Big)\quad(z_0\ne0),\qquad \ord_0W\ge\frac R2-\mu(0)\Big(r-\frac32\Big)-\frac12 .
\]
\end{lemma}

\begin{proof}
The loop $\gamma_0$ permutes the roots in $k$ cycles. On $\C^d$ the eigenvalue $1$ then has multiplicity $k$, so the other eigenvalues have total multiplicity $\mu(z_0)$. Passing to the quotient $\phi(\C^d)$ and to its submodule $V$ does not increase multiplicities, so $t=t(z_0)\le\mu(z_0)$. The $r-t$ orders in $V_1$ are distinct nonnegative integers, and an order in $V_\lambda$, $\lambda=e^{2\pi i\theta}\ne1$, is at least $\theta>0$. By \eqref{eq:local}
\begin{equation}\label{eq:tbound}
\ord_{z_0}W\ge\frac{(r-t)(r-t-1)}2-\frac{r(r-1)}2+\Theta=-\frac{t(2r-t-1)}2+\Theta,
\end{equation}
where $\Theta$ is the sum of the orders of the $t$ basis elements outside $V_1$.

At $z_0=0$ the loop interchanges $x_1=T(\sqrt z)$ and $x_2=T(-\sqrt z)$, so $\Delta\in V_{-1}$ and $t(0)\ge1$. In the triangular basis of $V_{-1}$ the order of $\Delta$ is the smallest order of a basis element that occurs in it, so by \eqref{eq:delta} some basis element has order $R/2$ and $\Theta\ge R/2$ at $z_0=0$.

If $r=1$, then $t\le1$ and \eqref{eq:tbound} gives the first claim. Let $r\ge2$ and $z_0\ne0$. For $t=0$ the bound is $0$. For $t\ge2$, $2r-t-1\le2r-3$ gives $\ord_{z_0}W\ge-t(r-\frac32)\ge-\mu(z_0)(r-\frac32)$. For $t=1$ and $\mu(z_0)\ge2$, $-(r-1)\ge-2(r-\frac32)$ because $r\ge2$. For $t=1$ and $\mu(z_0)=1$ the loop is a transposition, its only eigenvalue other than $1$ is $-1$, so $\theta=\frac12$ and $\ord_{z_0}W\ge-(r-1)+\frac12$. At $z_0=0$ the same cases with $\Theta\ge R/2$ give $\ord_0W\ge\frac R2-(r-1)$ when $t=1$ and $\ord_0W\ge\frac R2-t(r-\frac32)$ when $t\ge2$; both are at least $\frac R2-\mu(0)(r-\frac32)-\frac12$.
\end{proof}

\subsection{The point at infinity}

\begin{lemma}\label{lem:infty}
There is a set $S\subset\{1,\dots,d-1\}$ with $|S|=r$ and
\[
\ord_\infty W\ge-\sum_{j\in S}\beta_j+\frac{r(r-1)}2,\qquad\beta_j=\frac jd+\Big\lfloor\frac{L-j}{d}\Big\rfloor .
\]
\end{lemma}

\begin{proof}
Near $\infty$ the roots are $c^{-1/d}\zeta^jz^{1/d}(1+o(1))$, $\zeta=e^{2\pi i/d}$, and a loop around $\infty$ permutes them as one $d$-cycle. On $\C^d_0$ its eigenvalues are $\zeta,\dots,\zeta^{d-1}$, each simple, and so on $V$ they are simple and different from $1$. A generator of an eigenspace is a Puiseux series in $z^{1/d}$ whose exponents lie in one class $j/d+\Z$, $1\le j\le d-1$, with different $j$ for different eigenspaces. Since $|x_i|\le C|z|^{1/d}$ and $\deg q\le L$, its leading exponent is at most $L/d$, hence at most $\beta_j$. Lemma~\ref{lem:wr} with $s=z\to\infty$ shows $\ord_\infty W=-\sum\delta+r(r-1)/2$, where $\delta$ runs over the leading exponents.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
The order of $W$ is nonnegative off $\Sigma\cup\{\infty\}$, and since $L\ge d-1$ every $\beta_k$ is positive. If $r=1$, then \eqref{eq:sum} and Lemmas~\ref{lem:finite} and~\ref{lem:infty} give
\[
\frac R2\le\beta_j\le\sum_{k=1}^{d-1}\beta_k=\sum_{k=1}^{d-1}\Big\lfloor\frac{L-k}d\Big\rfloor+\frac{d-1}2\le\sum_{k=1}^{d-1}\Big\lfloor\frac{L-k}d\Big\rfloor+\frac{(d-1)(d-2)+1}2,
\]
since the last two terms differ by $(d-2)^2/2\ge0$. Let $r\ge2$. By \eqref{eq:sum}, Lemmas~\ref{lem:finite} and~\ref{lem:infty} and \eqref{eq:mu},
\[
\frac R2\le F(S):=\sum_{j\in S}\beta_j+(d-1)\Big(r-\frac32\Big)+\frac12-\frac{r(r-1)}2 .
\]
Adding an index to $S$ raises $F$ by $\beta_j+d-1-r\ge1$ when $r\le d-2$. So
\[
F(S)\le F(\{1,\dots,d-1\})=\sum_{k=1}^{d-1}\Big\lfloor\frac{L-k}d\Big\rfloor+\frac{d-1}2+(d-1)\Big(d-\frac52\Big)+\frac12-\frac{(d-1)(d-2)}2,
\]
which equals $\sum_k\lfloor(L-k)/d\rfloor+\frac{(d-1)(d-2)+1}2$.
\end{proof}

For $d=2,3$ the bound is $2\sum_k\lfloor(L-k)/d\rfloor+2d-3$, and for $d=L$ it is $(L-1)(L-2)+1$, the B\'ezout bound of \cite{omo}.

The argument uses no assumption on the monodromy group or on the branch points, and it does not require one branch of the curve $(F,G)$ at the origin.

\section{The lower bound}\label{sec:lower}

\begin{lemma}\label{lem:centre}
Let $p\in\C[t]$, $p=t^2+O(t^3)$, be indecomposable, that is, not of the form $A\circ B$ with $\deg A,\deg B\ge2$. If $q\in\C[t]$ and $R(p,q)=\infty$, then $q\in\C[p]$.
\end{lemma}

\begin{proof}
By \eqref{eq:inf}, $p$ and $q$ are invariant under $\sigma$, and so is every element of $K=\C(p,q)\subset\C(t)$. By L\"uroth's theorem $K=\C(h)$ for some $h\in\C(t)$, and $p=A\circ h$ with $A$ rational. We may take $h$ to be a polynomial. Indeed, $p^{-1}(\infty)=\{\infty\}$, so $A^{-1}(\infty)$ is a single point $c$ and $h^{-1}(c)=\{\infty\}$. For a M\"obius map $\nu$ with $\nu(c)=\infty$, the function $\nu\circ h$ has its only pole at $\infty$ and generates $K$. The element $t$ is not $\sigma$-invariant, so $t\notin K$ and $\deg h\ge2$. Now $p=A\circ h$ with $A$ rational, and $A^{-1}(\infty)=\{\infty\}$ shows that $A$ is a polynomial, of degree $\deg p/\deg h$. Indecomposability forces $\deg A=1$, so $K=\C(p)$. Finally $q$ is integral over $\C[p]$, because $t$ is, and $\C[p]$ is integrally closed in $\C(p)$. Hence $q\in\C[p]$.
\end{proof}

\begin{lemma}\label{lem:generic}
For every $d\ge2$ the real polynomials $p=t^2+a_3t^3+\dots+a_dt^d$ with $a_d\ne0$ that are indecomposable form a nonempty Zariski open dense subset of $\R^{d-2}$.
\end{lemma}

\begin{proof}
On the degree-$d$ locus the decompositions of type $d=ek$, $e,k\ge2$, form a relatively closed algebraic set. Indeed normalise the inner factor $B$ to be monic with $B(0)=0$. Then the leading coefficient $a_e$ of the outer factor $A$ equals that of $p$. Comparing coefficients of $t^{d-j}$ for $1\le j<k$ successively recovers $[t^{k-j}]B$ by division by $e a_e$. Subtract $a_e B^e$ and recover the other coefficients of $A$ in decreasing order from the terms of degrees $(e-1)k,\dots,0$. The residual identity $p=A(B)$ is a finite set of polynomial conditions after clearing powers of the nonzero leading coefficient.

Each such set is proper. With $A=\sum a_i t^i$ and $B=\sum b_i t^i$, we have $a_0=0$, $a_1b_1=0$ and $a_1b_2+a_2b_1^2=1$. If $b_1=0$, then $a_1=1/b_2$. If $a_1=0$, then $a_2=1/b_1^2$. Thus each branch is parametrised by at most $e+k-3<ek-2$ complex parameters. There are finitely many factorisations, possibly none. Their union cannot contain the Zariski dense real degree-$d$ locus. Its complement there is open and dense, also in the ordinary topology.
\end{proof}

\begin{theorem}\label{thm:lower}
Let $p$ be as in Lemma~\ref{lem:generic}, real and indecomposable, and $L\ge\max(d-1,3)$. There is a real $q$ with $q(0)=q'(0)=0$ and $\deg q\le L$ such that
\[
2L-2\Big\lfloor\frac Ld\Big\rfloor-1\le R(p,q)<\infty .
\]
\end{theorem}

\begin{proof}
Put $m_j=\lfloor(L-j)/d\rfloor$ for $1\le j\le d-1$ and
\[
U=\Big\{\sum_{j=1}^{d-1}t^jA_j(p):A_j\in\R[z],\ \deg A_j\le m_j\Big\}.
\]
The monomials $t^jp^k$ have leading degrees $j+dk\le L$, pairwise distinct and not divisible by $d$. So $\dim U=\sum_j(m_j+1)=L-\lfloor L/d\rfloor\ge2$ by \eqref{eq:closed}, and no nonzero element of $U$ is a polynomial in $p$, whose degrees are multiples of $d$. By Lemma~\ref{lem:centre}, $R(p,q)<\infty$ for every nonzero $q\in U$. The coefficients of $w,w^3,\dots,w^{2D-1}$ in $q(T(w))$ with $D=\dim U-1$ are $D$ real linear forms on $U$, so some nonzero $q\in U$ annihilates them. Then $R(p,q)\ge2D+1=2L-2\lfloor L/d\rfloor-1$. The coefficient of $w$ is $q'(0)$, and $q(0)=0$ for every element of $U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Upper bound: a weak focus with $\deg f\le n$, $\deg g=m'\le m$ gives by \eqref{eq:dict} a pair with $d=m'+1$, $L=n+1\ge\max(d-1,2)$, and $K=(R-1)/2$. Theorem~\ref{thm:upper} and its monotonicity in $d$ give $K\le L-\lfloor L/d\rfloor+(d-1)(d-4)/2$ with $d=m+1$, which is the stated bound.

Lower bound for the focus order: take $d=m+1$, $L=n+1$, a real indecomposable $p$ and $q$ from Theorem~\ref{thm:lower}. Put $P=p$, $F=q$, $g=P'/2$, $f=q'$. Then $\deg g=m$, $g(0)=0<g'(0)=1$, $\deg f\le n$, $f(0)=0$, and the origin is a weak focus of order $(R-1)/2\ge n-\lfloor(n+1)/(m+1)\rfloor$. The lower bound for $\widehat H_{n,m}$ is Corollary~\ref{cor:cycles}.

For $m=1,2$ the correction $m(m-3)/2+1$ vanishes, and $n-\lfloor(n+1)/2\rfloor=\lfloor n/2\rfloor$, $n-\lfloor(n+1)/3\rfloor=\lfloor(2n+1)/3\rfloor$ by checking residues.
\end{proof}

\subsection{Small limit cycles}

For real $p=t^2+O(t^3)$ of degree $d$ and $L\ge\max(d-1,3)$ define $U$ by the same basis as above, whether or not $p$ decomposes. Put $M=\dim U-1=L-\lfloor L/d\rfloor-1$ and let
\[
\Psi_p\colon U\to\R^{M+1},\qquad q\mapsto(o_1,o_3,\dots,o_{2M+1}),\qquad o_k=[w^k]\,q(T(w)).
\]
The basis $t^jp^k$ of $U$ satisfies $(t^jp^k)(T(w))=T(w)^jw^{2k}$, so the matrix of $\Psi_p$ has entries $[w^{2i+1-2k}]\,T(w)^j$, polynomial in the coefficients of $p$. The polynomials of degree at most $L$ with zero constant term are the direct sum of $U$ and the span of $p^i$ for $1\le i\le\lfloor L/d\rfloor$, by distinct leading degrees. The latter span has zero odd part. If $\Psi_p$ is an isomorphism, the greatest finite order for this $p$ is exactly $2M+1$, by taking the last coordinate vector. Over $\C$ we use the same monomial basis and the complex-linear map to $\C^{M+1}$.

\begin{lemma}\label{lem:cheb}
For $d\ge2$ and $L\ge\max(d-1,3)$ let $\alpha=\pi/d$ and let $C_d$ be the Chebyshev polynomial, $C_d(\cos x)=\cos dx$. Put
\[
h_d(t)=\frac{2\sin^2\alpha}{d^2}\big(1+C_d(t+\cos\alpha)\big).
\]
Then $h_d=t^2+O(t^3)$, $\deg h_d=d$, and $\Psi_{h_d}$ is an isomorphism. Hence $\Psi_p$ is an isomorphism for real $p=t^2+a_3t^3+\dots+a_dt^d$ in a nonempty Zariski open subset of $\R^{d-2}$.
\end{lemma}

\begin{proof}
Since $C_d(\cos\alpha)=-1$, $C_d'(\cos\alpha)=d\sin(d\alpha)/\sin\alpha=0$ and $C_d''(\cos\alpha)=d^2/\sin^2\alpha$, we have $h_d=t^2+O(t^3)$. Put $t(\varphi)=\cos(\alpha+\varphi)-\cos\alpha$. Then $C_d(t+\cos\alpha)=-\cos d\varphi$ and
\[
h_d(t(\varphi))=\frac{4\sin^2\alpha}{d^2}\sin^2\frac{d\varphi}2,\qquad w(\varphi)=-\frac{2\sin\alpha}d\sin\frac{d\varphi}2,
\]
an odd analytic diffeomorphism near $\varphi=0$ with $w=t+O(t^2)$. So the odd part of $q(T(w))$ in $w$ vanishes through degree $2M+1$ exactly when the odd part of $q(t(\varphi))$ in $\varphi$ does.

Let $q\in U$ with $\Psi_{h_d}(q)=0$ and write $q(t)=\sum_{j=0}^L\gamma_jC_j(t+\cos\alpha)$. Then $q(t(\varphi))=\sum_j\gamma_j\cos(j\alpha+j\varphi)$, whose odd part is $-\sum_j\gamma_j\sin(j\alpha)\sin(j\varphi)$. Here $\sin(j\alpha)=0$ exactly when $d\mid j$. Let $\mathcal I=\{1\le j\le L:d\nmid j\}$; then $|\mathcal I|=L-\lfloor L/d\rfloor=M+1$. The coefficient of $\varphi^{2i+1}$ in $\sin(j\varphi)$ is $(-1)^ij^{2i+1}/(2i+1)!$. After removing the row factors $(-1)^i/(2i+1)!$ and the column factors $j$, the coefficients for $0\le i\le M$, $j\in\mathcal I$ form the Vandermonde matrix of the distinct numbers $j^2$. Hence $\gamma_j\sin(j\alpha)=0$, so $\gamma_j=0$ for $j\in\mathcal I$. Then $q$ is a combination of $C_{rd}(t+\cos\alpha)=C_r\big(C_d(t+\cos\alpha)\big)$, a polynomial in $h_d$. As $U\cap\R[h_d]=\{0\}$, $q=0$.

The determinant of $\Psi_p$ in the basis $t^jp^k$ is a polynomial in $(a_3,\dots,a_d)$, nonzero at the real point $h_d$.
\end{proof}

The polynomial $h_d$ is the one behind the Chebyshev construction of \cite[Theorem~5]{omo}. It may be decomposable; Lemma~\ref{lem:cheb} does not need indecomposability.

\begin{proposition}\label{prop:cycles}
Fix $p$ and $L$ as above. Assume the map $q\mapsto\operatorname{odd}(q\circ T)$ is injective on $U$. This holds if $p$ is indecomposable or if $\Psi_p$ is invertible. With $g=p'/2$ fixed there is a weak focus of order $K\ge M$ from which arbitrarily small perturbations of $f$ alone, with $\deg f\le L-1$, produce at least $M$ distinct small hyperbolic limit cycles. If $\Psi_p$ is invertible, $K=M$.
\end{proposition}

\begin{proof}
For indecomposable $p$, injectivity follows from Lemma~\ref{lem:centre} and $U\cap\R[p]=\{0\}$. In the second case it follows from the first $M+1$ odd coefficients alone. Successively choose the least nonzero odd coefficient on the current subspace, normalise a vector on which it is one, and pass to its kernel. Each step reduces the dimension by one. This gives a basis $q_0,\dots,q_M$ and integers $0=k_0<\dots<k_M=K$ such that
\[
  \operatorname{odd}(q_j\circ T)(w)=w^{2k_j+1}+O(w^{2k_j+3}).
\]
Here $k_0=0$ since $t\in U$. If $\Psi_p$ is invertible there are no gaps. In all cases $F=q_M$ gives a focus of finite order $K\ge M$.

Choose $0<s_1<\dots<s_M$ and put $I_k=\int_0^{2\pi}\sin^{2k+2}\theta\,d\theta$. With $b_M=1$, choose real $b_0,\dots,b_{M-1}$ so that
\[
 A(z)=\sum_{j=0}^M I_{k_j} b_j z^{k_j},\qquad A(s_i^2)=0\quad(1\le i\le M).
\]
Indeed the interpolation matrix on the first $M$ powers is nonsingular, since a nonzero polynomial with at most $M$ terms has at most $M-1$ positive roots counted with multiplicity by Descartes' rule of signs. The same argument for $M+1$ terms makes all the prescribed roots simple.

For $\eta>0$ take
\[
 F_\eta=\sum_{j=0}^M b_j\eta^{2(K-k_j)}q_j .
\]
This polynomial tends to $q_M$ and its degree is at most $L$. In \eqref{eq:normal} put $w=\eta X$, $y=\eta Y$. The term $\eta^{-1}F_\eta(T(\eta X))$ has even part $O(\eta)$ and odd part
\[
 \eta^{2K}\left(\sum_{j=0}^M b_j X^{2k_j+1}+O(\eta^2)\right)
\]
in $C^1$ on compact sets. The energy calculation in Appendix~\ref{app:return}, Lemma~\ref{lem:unfolding}, now applies directly to this path. More explicitly, replace the common factor $\eta^{2K}$ by an independent $\xi$. The change $\Delta$ in half the squared radius after a turn from $(0,s)$ vanishes for $\xi=0$ by reversibility. At $(\eta,\xi)=(0,0)$ its $\xi$-derivative along the circle is $-s^2A(s^2)$. Analytic dependence gives
\[
 \eta^{-2K}\Delta(s,\eta,\eta^{2K})\longrightarrow -s^2A(s^2)
\]
in $C^1$ on any compact positive interval containing the $s_i$ in its interior. Each simple zero persists and gives a hyperbolic cycle whose radius tends to zero in the original coordinates.
\end{proof}

\paragraph{A singular example.}
Take $p=t^2+t^3-\tfrac34t^4$, $L=5$, $M=3$. This quartic is indecomposable. On $U$ the odd coefficient rows through degree seven have rank three, whereas the rows through degree nine have rank four. The pivot degrees are $1,3,5,9$. For instance $t^4+2t^5$ has leading odd term $\tfrac{11}2w^9$, and adding $\tfrac{44}9p$ places it in $U$ without changing its odd part. The polynomial
\[
 A(z)=I_4(z-1)(z-4)(z-9)(z+14)
\]
has no cubic term. It yields three hyperbolic cycles at fixed $g$ from a focus of order four. The four-cycle construction in Section~\ref{sec:m3} also varies $g$. The script \texttt{gap\_check.py} verifies the ranks and scaled polynomial exactly.

\begin{corollary}\label{cor:cycles}
For $m\ge1$ and $n\ge\max(m-1,2)$, $\widehat H_{n,m}\ge n-\lfloor(n+1)/(m+1)\rfloor$, and at least this many cycles occur for $g=p'/2$ whenever $p$ is indecomposable or belongs to the open set of Lemma~\ref{lem:cheb}, $d=m+1$, $L=n+1$. In particular $\widehat H_{n,1}=H^*_{n,1}=\lfloor n/2\rfloor$ and $\widehat H_{n,2}=H^*_{n,2}=\lfloor(2n+1)/3\rfloor$.
\end{corollary}

\begin{remark}\label{rem:generic}
For random rational $p$ with $d=3,4,5,6$ and $d\le L\le d+12$, exact rational row reduction (script \texttt{random\_p\_check.py}) gives the largest finite order exactly $2L-2\lfloor L/d\rfloor-1$, in agreement with Lemma~\ref{lem:cheb}. Larger orders need $p$ on the hypersurface $\det\Psi_p=0$.
\end{remark}

\begin{remark}
For the statistical problem of \cite{omo} one needs $q=O(t^3)$. The vanishing of $o_1$ gives $q=O(t^2)$, and subtracting $[t^2]q\cdot p$ leaves $R(p,q)$ unchanged and keeps $\deg q\le L$ when $L\ge d$. With \cite[Theorem~2]{omo} this realises the order $2L-2\lfloor L/d\rfloor-1$ at run length $L$ whenever $L\ge\max(d,3)$.
\end{remark}

\section{Cubic restoring forces}\label{sec:m3}

Christopher and Lynch \cite[Theorem~7 and Table~1]{cly} computed both maxima when one degree is three and the other is at most 50. In our convention $n=\deg F'$ for the degree parameter. Their real values for $4\le n\le50$ are
\[
 2\left\lfloor\frac{3(n+2)}8\right\rfloor .
\]
The printed real formula in their Theorem~7 appears to omit the factor two. We follow their table and the explicit restatement in Tian, Han and Xu \cite[Introduction]{thx}, who use $\deg F=n+1$. The complex maximum equals the real one for $n<6$ in this range and is $\lfloor3(n+2)/4\rfloor$ for $6\le n\le50$.

Fixing the cubic and allowing it to vary are different problems. Tian, Han and Xu \cite[Theorem~1.1]{thx} obtain Hopf cyclicity $\lfloor(3L-1)/4\rfloor$ for $g=x(1-2x+\tfrac89 x^2)$ and $\deg F=L$. Shi \cite{shi} studies the family $g=x-x^2-x^3/k$, $k\ne0$, for both polynomial and rational $F$. Our calculation below recovers known maxima on a shorter interval. It supplies explicit exceptional parameters through a determinant, exact real-root counts and a hyperbolic unfolding at simple real roots.

For $m=3$ the gap in Theorem~\ref{thm:main} is one, and the question is only whether the upper value $n+1-\lfloor(n+1)/4\rfloor$ is attained.

\begin{proposition}\label{prop:m3}
Let $L=n+1$ with $4\le n\le22$, put $\ell(n)=n-\lfloor(n+1)/4\rfloor$ and $P_c=t^2+t^3+ct^4$. Let $\Delta_L(c)$ be the determinant of $\Psi_{P_c}$ in the basis $t^jP_c^k$. Then $\Delta_L(c)=\kappa_Lc^{e_L}Q_L(c)$ with $\kappa_L\in\mathbb Q^\times$ and $Q_L\in\mathbb Q[c]$ squarefree and coprime to $c$ and to $4c-1$, and
\begin{enumerate}
\item over $\C$, the largest finite order is $2\ell(n)+3$ if $\deg Q_L\ge1$ and $2\ell(n)+1$ otherwise;
\item over $\R$, $\widehat H_{n,3}=H^*_{n,3}=\ell(n)+1$ if $Q_L$ has a real root and $\widehat H_{n,3}=H^*_{n,3}=\ell(n)$ otherwise.
\end{enumerate}
The data are in Table~\ref{tab:m3}. In particular the complex order stays at $2\ell(n)+1$ only for $n=5$, and $\widehat H_{n,3}=H^*_{n,3}=\ell(n)$ exactly for $n\in\{5,8,10,11,13,16,18,19,21\}$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:main}, $\ell(n)\le H^*_{n,3}\le\ell(n)+1$. If $\deg g\le2$, then $K\le\lfloor(2n+1)/3\rfloor\le\ell(n)$, which we checked for $4\le n\le22$. Let $\deg g=3$ and $P=2G=t^2+at^3+bt^4$, $b\ne0$. If $a=0$, $P$ is even, $T$ is odd, and only odd monomials $t^k$ of $F$ contribute odd coefficients; since $T^k=w^k+\dots$, the largest finite order is at most $L$, so $K\le n/2\le\ell(n)$. If $a\ne0$, the rescaling $P_c(t)=a^2P(t/a)$, $F_c(t)=a F(t/a)$ preserves the order and gives $P_c=t^2+t^3+ct^4$ with $c=b/a^2\ne0$. If $\Psi_{P_c}$ is an isomorphism, the largest finite order is $2\ell(n)+1$, by the discussion before Lemma~\ref{lem:cheb}. If $\Delta_L(c)=0$ with $c\ne0$, then $c\ne\frac14$ because $Q_L(\frac14)\ne0$, so $P_c$ is indecomposable (a quartic $t^2+t^3+ct^4$ is a composition of quadratics only for $c=\frac14$), and a nonzero $q\in U$ annihilated by $o_1,\dots,o_{2\ell(n)+1}$ has finite order at least $2\ell(n)+3$ by Lemma~\ref{lem:centre}. The factorisation of $\Delta_L$, the value $Q_L(\frac14)$, $\gcd(Q_L,Q_L')=1$ and the number of real roots were computed exactly over $\mathbb Q[c]$ by the script described below.

It remains to show $\widehat H_{n,3}=\ell(n)+1$ when $Q_L$ has a real root $c_0$; the other cases follow from $\widehat H\le H^*$ and Corollary~\ref{cor:cycles}. Write $M=\ell(n)$, let $A(c)$ be the matrix of $\Psi_{P_c}$ and parametrise $U$ by coordinates $v\in\R^{M+1}$, so that $(o_1,\dots,o_{2M+1})=A(c)v$. If $\dim\ker A(c_0)\ge2$, some nonzero $q\in U$ would also annihilate $o_{2M+3}$, giving a finite order at least $2M+5$ and contradicting Theorem~\ref{thm:main}; so $\ker A(c_0)$ is spanned by one $v_0$, and $o_{2M+3}\ne0$ at $(v_0,c_0)$ for the same reason. Then $\operatorname{adj}A(c_0)=\lambda v_0u_0^{\mathsf T}$ with $\lambda\ne0$ and $u_0^{\mathsf T}A(c_0)=0$, and Jacobi's formula gives $\Delta_L'(c_0)=\lambda\,u_0^{\mathsf T}A'(c_0)v_0$. Since $c_0\ne0$ is a simple root of $\Delta_L$, $A'(c_0)v_0\notin\operatorname{im}A(c_0)$. Hence on the slice $v\in v_0+H$, $H$ a complement of $\R v_0$, the map $(v,c)\mapsto A(c)v$ has invertible differential at $(v_0,c_0)$. So $o_1,o_3,\dots,o_{2M+1}$ are local coordinates on an $(M+1)$-parameter family of real systems with $\deg g=3$, $\deg f\le n$, and $o_{2M+3}\ne0$ at $(v_0,c_0)$. Lemma~\ref{lem:unfolding} gives $M+1$ small hyperbolic limit cycles.
\end{proof}

\paragraph{Reproducibility.} The script \texttt{m3\_exact.py} (Python with SymPy) builds $\Delta_L(c)$ from $[w^N]T^j=\frac jN[t^{N-j}](P_c/t^2)^{-N/2}$ over $\mathbb Q[c]$ for $5\le L\le23$, checks $M=\ell(n)$, $Q_L(0)Q_L(\frac14)\ne0$, $\gcd(Q_L,Q_L')=1$ and $\lfloor(2n+1)/3\rfloor\le\ell(n)$, and counts distinct real roots by exact isolation. Its last two columns are checked against the preceding formulas for all 19 rows of Table~\ref{tab:m3}.

\begin{table}[htbp]
\centering\small
\caption{The case $m=3$: lower bound $\ell(n)$, degree of $Q_L$, number of real roots, the largest complex focus order $K$ (column $\C$) and $\widehat H_{n,3}=H^*_{n,3}$ (column $\R$). The prediction \eqref{eq:cl} is $\ell(n)+1$.}\label{tab:m3}
\begin{tabular}{rrrrrr|rrrrrr}
\toprule
$n$ & $\ell$ & $\deg Q$ & real & $\C$ & $\R$ & $n$ & $\ell$ & $\deg Q$ & real & $\C$ & $\R$\\
\midrule
4 & 3 & 1 & 1 & 4 & 4 & 14 & 11 & 4 & 2 & 12 & 12\\
5 & 4 & 0 & 0 & 4 & 4 & 15 & 11 & 4 & 2 & 12 & 12\\
6 & 5 & 1 & 1 & 6 & 6 & 16 & 12 & 6 & 0 & 13 & 12\\
7 & 5 & 1 & 1 & 6 & 6 & 17 & 13 & 4 & 2 & 14 & 14\\
8 & 6 & 2 & 0 & 7 & 6 & 18 & 14 & 6 & 0 & 15 & 14\\
9 & 7 & 1 & 1 & 8 & 8 & 19 & 14 & 6 & 0 & 15 & 14\\
10 & 8 & 2 & 0 & 9 & 8 & 20 & 15 & 9 & 3 & 16 & 16\\
11 & 8 & 2 & 0 & 9 & 8 & 21 & 16 & 6 & 0 & 17 & 16\\
12 & 9 & 4 & 2 & 10 & 10 & 22 & 17 & 9 & 3 & 18 & 18\\
13 & 10 & 2 & 0 & 11 & 10 & & & & & & \\
\bottomrule
\end{tabular}
\end{table}

Up to nonzero constant factors, the first examples are $Q_5=4c+3$, $Q_6=1$, $Q_7=Q_8=4c+1$, $Q_9=80c^2+88c+85$, $Q_{10}=20c+3$, $Q_{11}=Q_{12}=112c^2+72c+23$, $Q_{14}=336c^2+152c+29$. The extremal real systems thus have $c=-\frac34,-\frac14,-\frac3{20}$ for $n=4$, $n=6,7$ and $n=9$. In the computed range the real value reaches the upper bound exactly when $n\equiv1,4,6,7\pmod8$, in agreement with \cite{cly,thx}.

For comparison, the file \texttt{largest\_order.txt} in the supplement to \cite{omo} reports orders $R=13,15,17$ for degree caps $(\deg p,\deg q)\le(5,L)$ with $L=6,7,8$, respectively. These give complex focus orders $6,7,8$ for $m=4$, $n=5,6,7$, in agreement with \cite[Table~1]{cly}.

\section{What remains open}\label{sec:open}

\begin{enumerate}
\item The constant for $m\ge4$. Between the bounds there is a gap $1+m(m-3)/2$. The prediction \eqref{eq:cl} is the lower bound plus $m-2$, and for $m=4$, $5\le n\le7$ it is attained over $\C$.
\item The real case $m=3$ for all $n$. The finite results of \cite{cly} go up to $n=50$. Our independent certificates cover $4\le n\le22$. Extending the pattern modulo eight to all larger $n$ would require, for example, control of the exceptional roots and their multiplicities for arbitrary $L$.
\item The diagonal. For $d=L$ Theorem~\ref{thm:upper} gives the B\'ezout bound $(L-1)(L-2)+1$. For $n=m$ the conjectured order $2n-4$ and the lower bound $2n-2\sqrt{2n}-O(n^{1/4})$ of \cite{omo} remain far from any known upper bound linear in $n$.
\end{enumerate}

\appendix
\section{Small cycles and the odd coefficients}\label{app:return}

This appendix proves the two facts about the return map used above. In the coordinates \eqref{eq:normal} write $\Phi(w)=F(T(w))=E(w)+\Phi_{\rm odd}(w)$ with $E$ even, $E=O(w^2)$, and $\Phi_{\rm odd}(w)=\sum_{j\ge0}o_{2j+1}w^{2j+1}$. Put $I_j=\int_0^{2\pi}\sin^{2j+2}\tau\,d\tau>0$. In polar coordinates $(w,y)=(\rho\sin\theta,\rho\cos\theta)$ one has $\theta'=1-y\Phi(w)/\rho^2=1+O(|o_1|+\rho)$, so for small $\rho$ and small $o_1$ every periodic orbit near the origin surrounds it and crosses $\{w=0\}$ transversally once with $y>0$ and once with $y<0$. Let $\mathcal P(s)$ be the analytic full-turn return map on $\{w=0\}$ in the signed coordinate $y=s$.

\begin{lemma}\label{lem:upper-cycles}
Let \eqref{eq:lienard} depend analytically on a parameter $\mu$, and at $\mu_0$ let $K\ge1$, $o_1=\dots=o_{2K-1}=0$ and $B=o_{2K+1}\ne0$. Then $\mathcal P(s,\mu_0)-s=-I_KBs^{2K+1}+O(s^{2K+2})$, and for $\mu$ near $\mu_0$ there are at most $K$ periodic orbits in a fixed neighbourhood of the origin.
\end{lemma}

\begin{proof}
At $\mu_0$ substitute $w=\eta X$, $y=\eta Y$ with $\eta>0$. Then \eqref{eq:normal} becomes
\[
X'=Y-\tilde E(\eta,X)-\eta^{2K}\tilde D(\eta,X),\qquad Y'=-X,
\]
with $\tilde E=\eta^{-1}E(\eta X)=O(\eta)$ even in $X$ and $\tilde D=\eta^{-2K-1}\Phi_{\rm odd}(\eta X)=BX^{2K+1}+O(\eta^2)$ odd in $X$. Replace $\eta^{2K}$ by an independent small parameter $\xi$ and let $Y_{\rm ret}(\eta,\xi)$ be the return of the orbit starting at $(0,1)$ to $\{X=0,Y>0\}$. For $\xi=0$ the field is reversible under $(X,Y,\tau)\mapsto(-X,Y,-\tau)$, so $Y_{\rm ret}(\eta,0)=1$. Since $\frac d{d\tau}\frac{X^2+Y^2}2=-X\tilde E-\xi X\tilde D$ and the orbit at $\eta=\xi=0$ is $(\sin\tau,\cos\tau)$,
\[
\frac{Y_{\rm ret}(\eta,\xi)^2-1}2=\xi\big(-I_KB+O(\eta)+O(\xi)\big).
\]
Setting $\eta=s>0$, $\xi=s^{2K}$ and multiplying by $s^2$ gives $\frac12(\mathcal P(s,\mu_0)^2-s^2)=-I_KBs^{2K+2}+O(s^{2K+3})$, and since $\mathcal P(s,\mu_0)=s+O(s^2)$ the first claim follows. By the Weierstrass preparation theorem the analytic function $\mathcal P(s,\mu)-s$ has at most $2K+1$ zeros in some interval $|s|<\delta$ for $\mu$ near $\mu_0$, one of them $s=0$. Each periodic orbit in the corresponding neighbourhood gives two nonzero zeros, so there are at most $K$ of them.
\end{proof}

\begin{lemma}\label{lem:unfolding}
Let $(P_\mu,F_\mu)$ be a real analytic family of real polynomial pairs with $P_\mu=t^2+O(t^3)$, $F_\mu(0)=0$ and $\mu\in\R^K$ near $\mu_0$. Suppose $K\ge1$ and that at $\mu_0$ we have $o_1=\dots=o_{2K-1}=0$ and $B=o_{2K+1}\ne0$, and that $\mu\mapsto(o_1,o_3,\dots,o_{2K-1})$ has invertible derivative at $\mu_0$. Then for $\mu$ arbitrarily close to $\mu_0$ the system \eqref{eq:lienard} with $g=P_\mu'/2$, $F=F_\mu$ has $K$ distinct hyperbolic limit cycles in an arbitrarily small neighbourhood of the origin.
\end{lemma}

\begin{proof}
By the inverse function theorem $(o_1,o_3,\dots,o_{2K-1})$ are local coordinates near $\mu_0$. Fix $0<s_1<\dots<s_K$ and define $d_0,\dots,d_{K-1}$ by
\[
\sum_{j=0}^KI_jd_jz^j=I_KB\prod_{i=1}^K(z-s_i^2),\qquad d_K=B .
\]
For small $\eta>0$ choose $\mu(\eta)$ with $o_{2j+1}(\mu(\eta))=\eta^{2(K-j)}d_j$ for $0\le j<K$; then $\mu(\eta)-\mu_0=O(\eta^2)$. The substitution $w=\eta X$, $y=\eta Y$ gives $X'=Y-E_\eta(X)-\eta^{2K}D_\eta(X)$, $Y'=-X$ with $E_\eta=O(\eta)$ even and $D_\eta(X)=\sum_{j=0}^Kd_jX^{2j+1}+O(\eta^2)$ odd, uniformly in $C^1$ on compact sets. Replace $\eta^{2K}$ by $\xi$, let $\mathcal P(s,\eta,\xi)$ be the return to $\{X=0,Y>0\}$ for $s$ in a compact interval $[a,b]\subset(0,\infty)$ containing all $s_i$ in its interior, and put $\Delta=\frac12(\mathcal P^2-s^2)$. As before $\Delta(s,\eta,0)=0$, and along $(s\sin\tau,s\cos\tau)$
\[
\partial_\xi\Delta(s,0,0)=-\sum_{j=0}^KI_jd_js^{2j+2}=-s^2I_KB\prod_{i=1}^K(s^2-s_i^2).
\]
Hence $\eta^{-2K}\Delta(s,\eta,\eta^{2K})=-s^2I_KB\prod_i(s^2-s_i^2)+o(1)$ in $C^1([a,b])$, and for small $\eta$ each simple zero $s_i$ persists as a simple zero $s_i(\eta)$. There $\partial_s\Delta=s(\partial_s\mathcal P-1)\ne0$, so the corresponding periodic orbits are hyperbolic. As $\eta\to0$, $\mu(\eta)\to\mu_0$ and the cycles shrink to the origin.
\end{proof}

\paragraph{Note on AI use.} This work was directed by the author and produced with substantial use of large language models (OpenAI ChatGPT, Anthropic Claude). The proofs have not been formalised. The supplement contains the exact calculations for this paper. The comparison for $m=4$ uses the published output of \cite{omo}.

\end{document}